\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,linktoc=all]{hyperref}
\hypersetup{pdftitle={Polynomial-time simulation of repeated quantum measurements with shared phases},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}{Question}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\ket}[1]{\lvert #1\rangle}

\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\Sym}{Sym}

\newcommand{\go}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\thm}[1]{\go{#1}{Thm.}}
\newcommand{\prop}[1]{\go{#1}{Prop.}}
\newcommand{\cor}[1]{\go{#1}{Cor.}}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\title[Repeated measurements with shared phases]{Polynomial-time simulation of repeated\\ quantum measurements with shared phases}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{18 December 2026}

\begin{document}
\begin{abstract}
A random diagonal unitary is drawn once and reused throughout a quantum experiment. For a fixed number of amplitude functions of bounded matrix product bond dimension and explicit polynomial-size controls, we compute record probabilities and conditional states after averaging. The bit cost is polynomial in the number of qubits, uses and input bits. The phase law need only match the balanced moments of independent uniform phases through the prescribed order. Taking a formal logarithm reduces the integration to symmetric powers of local matrices. For successful coherent paths we also compare the unnormalized output in positive order with a Gaussian integral. The bound is sharp at order two and survives rare conditioning.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\tableofcontents

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.272\textwidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
\textsc{Hypotheses}&\textsc{Conclusion}&\textsc{Result / proof}\\
\midrule
Fixed amplitude count and bond & Polynomial bit time for the averaged output with a growing number of uses & \thm{main}\,\textperiodcentered\,\hyperref[pf:main]{p.~\pageref*{pf:main}}\\
Rational prefix probabilities & Conditional sampling in expected polynomial time & \cor{sam}\,\textperiodcentered\,\hyperref[pf:sam]{p.~\pageref*{pf:sam}}\\
Homogeneous coherent paths & Two-sided Gaussian comparison with a sharp second-order constant & \thm{gauss}\,\textperiodcentered\,\hyperref[pf:gauss]{p.~\pageref*{pf:gauss}}\\
Two-dimensional return space & Integer recurrence retaining the off-diagonal entry through 256 calls & \prop{example}\,\textperiodcentered\,\hyperref[pf:example]{p.~\pageref*{pf:example}}\\
\bottomrule
\end{tabularx}
\end{center}

\section{One draw for the whole experiment}

After a diagonal evolution, project onto a logical subspace, rotate the surviving state and repeat. Success changes the distribution of the phases seen at the next call. Iterating a one-step average can therefore change the survival probability by many orders of magnitude.

We work in the computational basis of $n$ qubits. Write $U\ket{x}=z_x\ket{x}$ for $x\in\{0,1\}^n$. Throughout a run all calls use the same $U$. Our reference law assigns independent uniform circular phases to the basis labels. The assumption on the law used in the experiment is
\begin{equation}\label{eq:phase}
 \E\prod_{a=1}^j z_{x_a}\overline{z_{y_a}}
 =\1\{\text{the two lists have the same multiset}\},
 \qquad 0\le j\le k.
\end{equation}
This is the moment condition for a diagonal-unitary design in the chosen basis \cite{NKM,IM}. The right side equals one even for repeated words. Each distinct word must occur equally often on the two sides.

For instance, index the basis by integers $0\le x<2^n$ and take
\[
 E_x=\log L_{2(4+x)},\qquad z_x=\exp(isE_x),
\]
where $L_j$ is the Lucas number with $L_0=2,L_1=1$. Use the Ces\`aro mean over $0\le s\le T$ as $T\to\infty$. The energies are rationally independent. Clear denominators in a proposed dependence and exponentiate. For the largest index $j$ of a Lucas number appearing with nonzero exponent, a primitive prime of the Fibonacci number $F_{2j}=F_jL_j$ divides $L_j$ and no earlier Lucas term. Such a prime exists by Carmichael's theorem \cite[Theorem~2.4]{Pong}, since $2j>12$. Integrating a single exponential proves \eqref{eq:phase}. For a fixed order budget a probability law on a finite interval also suffices. For each distinct positive frequency difference between two sums of $k$ energies, convolve with one uniform law on a full period of that difference. The resulting characteristic function vanishes at every required nonzero frequency. Padding both lists by the same energies covers all smaller orders. These realizations specify the average to be evaluated.

\subsection{Amplitude functions}
Let $A=(A_1,\ldots,A_r)$ where
\begin{equation}\label{eq:amp}
 A_j=\sum_x a_j(x)z_x,\qquad
 a_j(x)=l_j^{\mathsf T}M_{j1}(x_1)\cdots M_{jn}(x_n)r_j .
\end{equation}
The intermediate matrix dimensions are at most $b$, the bond dimension. Entries are complex rationals. We also allow a fixed number field with fixed arithmetic, complex conjugation and a specified embedding. The length $L$ includes all local matrices, boundary vectors and control data.

Let $W$ be an isometry from an $a$-dimensional logical space whose columns are matrix product states of bond at most $b_0$. For successful projection onto its image the logical Kraus matrix is
\[
 W^\dagger U W,\qquad
 (W^\dagger U W)_{ij}=\sum_x \overline{W_{xi}}W_{xj} z_x .
\]
Thus $r=a^2$ and $b\le b_0^2$, by tensoring the local matrices for the two columns. Logical controls need not commute with this matrix. An explicit auxiliary memory is allowed. On failure one may stop, or discard the register and prepare a new one. The reduced memory on failure is its unnormalized state before the call less the partial trace of the success branch. This follows from the trace-preserving sum of the two outcomes.

\begin{theorem}\label{main}
Fix $r,b$. For a prescribed transcript, suppose its unnormalized output is obtained from an explicit initial matrix by a polynomial-length sequence of linear maps on matrices of polynomial dimension. The map entries are explicit polynomials in $A,\overline A$ with coefficients in the stated field. Assume bidegrees at most $(k,k)$ throughout, and equal holomorphic and antiholomorphic degrees in each monomial to be averaged.

Under \eqref{eq:phase} the averaged output, the probability of the record and its conditional state when this probability is positive are computable deterministically in polynomial bit time and space in $n,k,L$. Here $k$ counts uses, and $L$ includes the explicit polynomial coefficients of the controls.
\end{theorem}

A sequence of $k$ calls in the return experiment has these degree bounds. A success uses one amplitude on each side, a failure after discard uses a difference of degrees zero and one on each side, and intervening logical operations have degree zero. The essential simplification in the proof is that the logarithm of the moment generating series is a sum over single words. All copies associated with one word can then be kept in symmetric tensor spaces. This is why $k$ may grow while the number of amplitude functions and their bond dimensions stay fixed.

\clearpage
\section{Computing the joint moments}

\begin{proof}[Proof of Theorem~\ref{main}]\phantomsection\label{pf:main}
For multi-indices use $u!=\prod_j u_j!$ and $|u|=\sum_j u_j$. In formal power series set
\begin{equation}\label{eq:F}
 F(w)=\sum_{m\ge0}\frac{w^m}{(m!)^2},\qquad
 \log F(w)=\sum_{m\ge1}\frac{\kappa_m w^m}{(m!)^2}.
\end{equation}
Work first with independent phases and use two sets of commuting variables $s,t$. Expanding both exponentials at a word $x$ leaves only matching powers of its phase. Thus
\begin{align}
 \mathcal M(s,t)
 &=\sum_{u,v}\frac{\E[A^u\overline A^v]}{u!v!}s^u t^v \notag\\
 &=\prod_x F\left(\Big(\sum_j s_j a_j(x)\Big)
                      \Big(\sum_j t_j\overline{a_j(x)}\Big)\right).
 \label{eq:M}
\end{align}
By \eqref{eq:phase}, the balanced coefficients through order $k$ agree for the given law.

For $|u|=|v|=m>0$, the multinomial coefficients in the two powers cancel the two factorials in \eqref{eq:F}. Hence
\begin{equation}\label{eq:S}
 [s^u t^v]\log\mathcal M
 =\frac{\kappa_m}{u!v!} S_{uv},\qquad
 S_{uv}=\sum_x\prod_{j=1}^r a_j(x)^{u_j}\overline{a_j(x)}^{v_j}.
\end{equation}
All other coefficients of the logarithm vanish. Truncation at bidegree $(k,k)$ leaves at most $\binom{k+r}{r}^2$ entries.

\smallskip
\noindent\emph{The common word.}
For site $i$ and bit $e$, take
\[
 D_i(e)=\bigotimes_{j=1}^r
 \left(\Sym^{u_j} M_{ji}(e)\otimes
       \Sym^{v_j}\overline{M_{ji}(e)}\right).
\]
A zeroth symmetric power is the scalar one. Let $l^\vee,r^\circ$ be the induced boundaries, acting dually on the left. Then
\begin{equation}\label{eq:common}
 S_{uv}=l^\vee\prod_{i=1}^n\bigl(D_i(0)+D_i(1)\bigr)r^\circ .
\end{equation}
Indeed, for a fixed word, taking powers of a scalar matrix product tensors its boundaries with themselves. The resulting pure powers lie in the symmetric subspaces, preserved by all intervening tensor powers. Expanding the product of the site sums in \eqref{eq:common} chooses just one bit per site, as required in every factor of \eqref{eq:S}.

The largest intermediate dimension is at most
\begin{equation}\label{eq:dim}
 \prod_{j=1}^r\binom{u_j+b-1}{b-1}\binom{v_j+b-1}{b-1}
 \le(k+1)^{2r(b-1)}.
\end{equation}
The bound follows by specifying all but one occupation number in each factor. Monomial bases and their duals require only field arithmetic. The induced maps follow by expanding products of at most $k$ linear forms in at most $b$ variables.

\smallskip
\noindent\emph{Integration and bit lengths.}
The recurrence
\[
 \kappa_m=1-\sum_{j=1}^{m-1}
      \binom{m-1}{j-1}\binom mj\kappa_j
\]
follows from $F'=F(\log F)'$. The logarithm series gives
$\log(1+|\kappa_m|)=O(m\log(m+1))$ by summation over compositions of $m$. Exponentiate the truncated logarithm in \eqref{eq:S} and multiply by $u!v!$. This recovers the required mixed moments. Propagate the transcript symbolically in the $2r$ variables and apply this moment functional to its output.

One common denominator for the explicit input has bit length $O(L)$. In \eqref{eq:common} each site uses at most $2k$ copies of its entries. Multinomial coefficients cost $O(k\log(k+1))$ bits per power and the sum over words costs at most $n$ further bits in an absolute-sum bound. A common denominator for the truncated logarithm may include $(k!)^2$. Its exponential through order $k$ uses at most $k$ nonconstant factors and a further denominator dividing $k!$. The symbolic transcript uses linear maps, so denominators can be cleared once per step. The logarithms of the path counts and convolution sizes are polynomial in the stated parameters. The fixed field case has the same bounds using the fixed multiplication table. All retained arrays therefore have polynomial bit size. Taking the trace and dividing by the positive averaged trace give the last two assertions.
\end{proof}

\begin{corollary}\label{sam}
Suppose rational joint probabilities can be computed as above for every prefix, with polynomially many possible next outcomes and polynomial-time construction of the corresponding controls. There is an expected polynomial-time sampler for the record law, also conditional on a prescribed positive prefix.
\end{corollary}
\begin{proof}\phantomsection\label{pf:sam}
At every step divide joint probabilities by the current prefix mass. Clear the denominators and draw a uniform integer below the total weight. Rejection from the next power of two takes fewer than two trials in expectation. Starting at the given prefix incurs no reciprocal probability factor.
\end{proof}

For instance, for $k$ independently prepared repetitions of the same binary test at one shared time, with success probability $|A_1|^2$ conditional on the phases, the entire success histogram is
\[
 \Pr(J=j)=\binom kj\sum_{l=0}^{k-j}(-1)^l
       \binom{k-j}l\,\E |A_1|^{2(j+l)} .
\]
This output requires neither drawing the time nor determining a posterior density for it.

\section{A relative comparison with Gaussian amplitudes}

Write $A=\sum_x a_x z_x$ in column notation. Put $\Sigma=\sum_x a_xa_x^\dagger$ and work on its range, the zero case being immediate. Define
\[
 b_x=\Sigma^{-1/2}a_x,\quad
 \beta=\left\|\sum_x(b_xb_x^\dagger)^{\otimes2}\right\|_{\rm op}
 \le\max_x\|b_x\|^2 .
\]
The inequality uses $\sum b_xb_x^\dagger=I$ and $b_xb_x^\dagger\preceq\|b_x\|^2I$ on the second factor. Let $G=\sum_x a_x g_x$ for independent standard circular complex Gaussians of second moment one. Let $f$ interpolate the values $f(j)=2^{-j}$ linearly between successive nonnegative integers.

\begin{theorem}\label{gauss}
Let $P$ be a vector-valued homogeneous holomorphic polynomial of degree $k$. With $c_k=f(\binom{k}{2}\beta)$,
\begin{equation}\label{eq:order}
 c_k\,\E[P(G)P(G)^\dagger]\preceq
 \E[P(A)P(A)^\dagger]\preceq\E[P(G)P(G)^\dagger].
\end{equation}
At degree two the largest lower factor valid for every $P$ is $1-\beta/2$ on a nonzero covariance range. The comparison allows any number of amplitude functions.
\end{theorem}
\begin{proof}\phantomsection\label{pf:gauss}
After whitening, the matrix $B$ with columns $b_x$ has isometric adjoint. In the symmetric tensor power of the label space take the normalized occupation basis indexed by $m=(m_x)$ with $\sum m_x=k$. Here the order-$k$ moment operator of a column $y$ means $\E[(yy^\dagger)^{\otimes k}]$. Its normalized occupation coordinate in the vector $y^{\otimes k}$ is
\[
 \left(\frac{k!}{\prod_xm_x!}\right)^{1/2}\prod_x y_x^{m_x}.
\]
The phase moment operator is diagonal with entries $k!/\prod m_x!$, by \eqref{eq:phase}. The Gaussian moment operator has diagonal entries $k!$, since $\E |g_x|^{2j}=j!$.

For any unit symmetric tensor $v$ in the whitened space, the squared occupation coordinates of $(B^\dagger)^{\otimes k}v$ define a probability law. The ratio of the two quadratic forms on $v$ is the expectation of $1/\prod m_x!$. Set $C(m)=\sum_x\binom{m_x}{2}$. The equal-label projector for a given pair of slots compresses to the operator defining $\beta$ on those slots. Summing over pairs gives $\E C\le\binom{k}{2}\beta$. Since $j!\le 2^{\binom j2}$ and $f$ is convex and decreasing,
\[
 \E\frac1{\prod_x m_x!}\ge\E f(C)\ge f(\E C)\ge c_k.
\]
The upper bound follows from $\prod m_x!\ge1$. At $k=2$ the ratio operator is
$I-\frac12\sum_x(b_xb_x^\dagger)^{\otimes2}$, with the subtracted term supported on the symmetric space. This proves sharpness. Undo whitening and apply the linear map representing $P$ on the symmetric power.
\end{proof}

For independent phases the order extends to sums of homogeneous pieces through degree $k$ by orthogonality of unequal degrees. For a time law this extension needs the same vanishing of unbalanced moments, obtainable with an independent global phase. Homogeneous success paths already satisfy \eqref{eq:order}. Sums of their outer products preserve it. The Gaussian integrals serve as comparison forms. A complement obtained by subtraction is evaluated by Theorem~\ref{main}.

A common positive map preserves \eqref{eq:order}. On normalizing its two nonzero outputs the trace distance is at most
$(1-\sqrt{c_k})/(1+\sqrt{c_k})$, by the projective distance inequality of Reeb, Kastoryano and Wolf \cite[Proposition~7]{RKW}. Indeed the projective distance of this pair at most $\log(1/c_k)$, invariant under separate scaling. This is why a very small survival probability does not amplify the bound.

\section{A coherent return experiment}

Encode $\ket j$ as $\ket j\ket{+}^{\otimes(n-1)}$. Write $m=2^{n-1}$ and
$A_j=m^{-1}\sum_{x:x_1=j}z_x$ for $j=0,1$. These two amplitudes have bond one. Before each evolution rotate the logical bit by
\[
 R=\frac15\begin{pmatrix}3&-4\\4&3\end{pmatrix}.
\]
After each evolution project onto the code. On success at every step the unnormalized vector from $\ket0$ is $(\diag(A_0,A_1)R)^k\ket0$.

\begin{proposition}\label{example}
Starting with $a=(1)$ and $b=(0)$, repeat $a'=(3a-4b,0)$, $b'=(0,4a+3b)$ simultaneously $k$ times. Define $T_0=1$ and
\begin{equation}\label{eq:mom}
 T_l=m\sum_{j=1}^l\binom{l-1}{j-1}\binom lj\kappa_jT_{l-j}.
\end{equation}
The unnormalized averaged state on all successes is
\begin{equation}\label{eq:matrix}
 \frac1{(5m)^{2k}}\sum_{j=0}^k T_j T_{k-j}
 \begin{pmatrix}a_j^2&a_jb_j\\a_jb_j&b_j^2\end{pmatrix}.
\end{equation}
\end{proposition}
\begin{proof}\phantomsection\label{pf:example}
The two polynomial components are $5^{-k}\sum_j(a_j,b_j)^{\mathsf T}A_0^{k-j}A_1^j$ by the rotation and diagonal multiplication. Distinct indices $j$ are orthogonal after averaging, while terms of the same index interfere. Under the reference law the two phase groups are independent. The absolute moment of order $2l$ of a sum of $m$ phases is $T_l=(l!)^2[w^l]F(w)^m$ by \eqref{eq:M}. Differentiating this identity gives \eqref{eq:mom}. Substitution proves \eqref{eq:matrix}.
\end{proof}

An independent recurrence counts the number of distinct labels used. Set $D_{0,0}=1$, with all other boundary values zero. For $1\le h\le l$,
\[
 D_{l,h}=\sum_{j=1}^{l-h+1}\binom lj^2D_{l-j,h-1},
 \qquad T_l=\sum_{h=0}^l\binom mh D_{l,h}.
\]
For a fixed set of $h$ labels choose the $j$ occurrences of its first label independently on the two sides. The remaining $h-1$ labels must all occur.

\Needspace{16\baselineskip}
\subsection{Values for 256 qubits}
Take the Lucas spectrum of Section~1 and its long-time average, or a common time law matching the moments through order 256. The table reports the trace of \eqref{eq:matrix} and two entries after normalization. Values were rounded after integer summation and rational division.

\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Calls & Probability of all returns & $\rho_{00}$ & $\rho_{01}$\\\midrule
4 & $5.73583455376\cdot10^{-307}$ & 0.5584015254 & $-0.0024406133$\\
16 & $9.18166537486\cdot10^{-1219}$ & 0.6164554528 & $-0.1014226646$\\
64 & $6.19192821300\cdot10^{-4838}$ & 0.6343431764 & $-0.1028214854$\\
128 & $5.13727145639\cdot10^{-9638}$ & 0.6375010418 & $-0.1040521828$\\
256 & $8.64740525824\cdot10^{-19200}$ & 0.6390360938 & $-0.1046368391$\\
\bottomrule
\end{tabular}\end{center}

In particular, at 256 calls the normalized posterior state, before any logical readout, is
\[
 \rho_{\rm succ}\simeq\begin{pmatrix}
  0.639036093762570&-0.104636839111610\\
  -0.104636839111610&0.360963906237430
 \end{pmatrix}.
\]
With fresh phases at each call, $\E|A_j|^2=1/m$ and unitarity of $R$ give total probability $m^{-k}$. At 256 calls the shared-time probability is about $1.49624515538\cdot10^{452}$ times this value. The whitened columns are $m^{-1/2}$ times one of two orthogonal unit vectors with $m$ copies of each, so $\beta=1/m$. Here $1-c_k=16320/2^{255}<2.82\cdot10^{-73}$. The normalized trace distance from the Gaussian comparison state is below $7.05\cdot10^{-74}$.

\subsection{Finite checks}
Both recurrences for $T_l$ agreed through 256 at $m=2^{255}$. The denominator in \eqref{eq:matrix} has 131749 bits at the largest order. For two and three qubits, grouping ordered physical labels by equal multisets reproduced all three entries at each order from one through six.

For an overlapping pair of bond-two functions, take the three-bit arrays in binary order
\[
 (-8,17-17i,11-11i,28i,3-3i,24i,18i,-27-27i),\quad
 (6,30,0,-36,-10,-26,4,16).
\]
Direct word sums agreed with \eqref{eq:common}. All 29 mixed moments at orders one to three agreed with the sum over ket words and distinct permutations on the bra. The moment for $u=(2,1)$, $v=(1,2)$ was $-510028416-109835885568i$. For two matrices with orthonormal complex rows of sizes $2\times5$ and $3\times8$, direct occupation sums through order four satisfied \eqref{eq:order}. The smallest normalized eigenvalues at order two were approximately $0.7149652975$ and $0.7785273853$, agreeing with $1-\beta/2$ to within $10^{-12}$.

\section{An open question}
\begin{question}
For $k\ge3$ and $0<\beta_0\le1$, what is the largest lower factor in \eqref{eq:order} valid for every whitened family with $\beta\le\beta_0$?
\end{question}
The two-slot operator determines the mean number of collisions. At higher order the factorial weights distinguish, for instance, disjoint pairs from multiple occupation in a single label. Determining which occupation laws can arise from the symmetric power of one isometry would address this distinction.

\bibliographystyle{amsplain}
\bibliography{01-Repeated-quantum-measurements}
\end{document}